\documentclass[11pt,letterpaper]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks,pdftitle={Answers to six questions of Peres, Schramm and Steif on dynamical percolation on trees},pdfauthor={Ian D'Ambrosio}]{hyperref}
\newtheorem{theorem}{Theorem}
\title[Dynamical percolation on trees]{Answers to six questions of Peres, Schramm and Steif on dynamical percolation on trees}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}

\date{December 28, 2026}
\begin{document}
\begin{abstract}
We answer six questions that Peres, Schramm and Steif posed in 2009.
Consider stationary dynamical percolation on a spherically symmetric tree
with edge probabilities bounded away from zero and one.
Let $w_n$ be the expected number of vertices at level $n$ connected to the root.
If $w_n\asymp n^2$, the times of root survival have almost surely only
finitely many components in each bounded interval.
Suppose now that the root survives with positive probability at a fixed time.
The upper bound $w_n=O(n\log^2 n)$ alone implies that times with no infinite
cluster are almost surely dense.
Without any growth bound, pivotal switches are almost surely dense in the
boundary of the survival set. Yet a first visit after a gap need not be
a pivotal switch. On a tree of unbounded degree an interval of survival
need not end at a gap.
For general trees an elementary example shows why summable influences
do not control visits on a null set of times.
\end{abstract}
\maketitle

\section{Survival times and changes of state}

When the root first connects to infinity after a gap, must an edge
change state at that instant? On a finite tree the first connection
to the last level requires such a change. On an infinite tree the
first connection times to successive levels can increase strictly
along a subsequence. We give a binary tree on which the limiting
visit need not be a pivotal switch. Yet in the same model every
boundary point of the survival set is a limit of pivotal switches
or is itself such a switch.

These are Questions 4 and 6 of Peres, Schramm and Steif
\cite[Section~8]{PSS}. Our answers to their six questions, in order,
are No, No, Yes, No, No and Yes. We distinguish two operations throughout:
passing to infinite depth at one time and finding a time that works
at every depth.

\subsection{Conventions}
We use stationary dynamical bond percolation \cite{HPS} on the whole
real line. Each edge has an independent Poisson clock of rate one.
At each refresh it takes an independent Bernoulli state with its
prescribed open probability. A switch is a refresh that changes the
state. Following \cite{PSS}, we include both endpoints of each open
spell. Almost surely no two clocks ring together. At a switch we thus
use the adjacent configuration in which the switching edge is open.

On a locally finite rooted tree let
\[
 Z=\{t\in\mathbb R:\rho\overset{t}{\leftrightarrow}\infty\}
\]
be the times when the root $\rho$ survives, that is, starts an infinite
open ray. We call these times visits. The times of connection to a
fixed level form a closed set, locally a finite union of intervals.
Their decreasing intersection is $Z$ by finite branching. For example,
if the only path to level two has successive edges open on $[0,2]$
and $[1,3]$ within the observation window $[0,3]$, the connection set
there is $[1,2]$, including the closing switch at 2.

An edge is pivotal if forcing it open gives root survival and forcing
it closed gives failure, with all other states unchanged. A flip time
is a visit at which a pivotal edge switches. Failure at the root need
not mean nonpercolation. The latter means that there is no infinite
cluster anywhere. We call such a time exceptional when the graph
percolates almost surely at each fixed time.

Except in Question 2 the trees are spherically symmetric. The number
of children and the edge probabilities depend only on the level.
All probabilities lie in $[\epsilon,1-\epsilon]$ for some $\epsilon>0$.
Write $w_n$ for the expected number of vertices reached from the root
at level $n$ at a fixed time. Constants in comparisons can depend on
the tree unless we specify uniformity. We write $A\asymp B$ when each
quantity bounds the other up to a positive constant. Logarithms are natural.

\subsection{How the arguments fit together}
We start with Question 3 because the same two estimates for a single
time also enter the other proofs. With positive fixed-time survival,
the upper bound $w_n=O(n\log^2 n)$ alone gives dense exceptional
times of nonpercolation. We find a time at which the normalized count
drops by a fixed amount, then repeat below the exposed levels.
For Question 1, $w_n\asymp n^2$ instead gives a locally finite boundary.
Here we must keep a connection throughout a short interval, even though
the ray can change.

Question 2 concerns general graphs. Its elementary negative answer turns on a
null set of visits that bounded variation up to almost everywhere
equality cannot detect. For Questions 4--6 we return to symmetric trees
with positive fixed-time survival. Besides the two assertions about
flips above, we show that an interval component of $Z$ can end without
an adjacent gap. Our example uses unbounded degrees and leaves the
bounded-degree case open. The last proof explains why the null-set obstruction
from Question 2 disappears under these hypotheses.

\section{Extinction under a one-sided growth bound}

\noindent\textbf{Question 3} (Peres, Schramm and Steif, p.~513).
``Does the conclusion of Theorem 1.2(ii) hold under the weaker assumptions that
\[
 \limsup_n\frac{w_n}{n(\log n)^\alpha}<\infty
\]
for some $\alpha\le 2$ and the tree percolates with positive probability at a fixed time?''

\begin{theorem}
Yes. Suppose that the tree is spherically symmetric, with positive
fixed-time survival and $w_i\le C i\log^2 i$ for all sufficiently large $i$.
Almost surely the times with no infinite cluster form a dense $G_\delta$.
\end{theorem}

Instead of comparing trees, we look for a decrease in the number of
reached vertices divided by its natural scale. A single decrease need
not kill every path. Its size, however, does not depend on the current
population. This makes a finite iteration possible.

\subsection{Static estimates}
At step $i$ each parent has $d_i$ children and the edges have open
probability $p_i\in[\epsilon,1-\epsilon]$. Write $w_0=1$ and
$w_i=\prod_{h=1}^i d_hp_h$. For a vertex at level $i\le b$, let
$q_{i,b}$ denote its probability of reaching level $b$ by descent.
Then
\begin{equation}\label{eq:static}
 \frac{1}{w_i q_{i,b}}\ge\frac12\left(\frac1{w_i}+
 \sum_{h=i+1}^b\frac{1-p_h}{w_h}+\frac1{w_b}\right).
\end{equation}
Indeed, for $i<b$, put $x=p_{i+1}q_{i+1,b}$ and $d=d_{i+1}$.
The difference
\[
 \frac1{1-(1-x)^d}-\frac1{dx}
 =\frac{\sum_{h=0}^{d-1}(1-x)^h(d-1-h)/d}{\sum_{h=0}^{d-1}(1-x)^h}
 \ge\frac{d-1}{2d}
\]
is a weighted average with decreasing weights on decreasing terms.
The first denominator on the left is $q_{i,b}$. Divide by $w_i$ and
sum over the steps, using $1/(d_{i+1}w_i)=p_{i+1}/w_{i+1}$.
This gives \eqref{eq:static}, since $q_{b,b}=1$.
Positive fixed-time percolation gives positive root survival: some
vertex starts an infinite descending ray with positive probability,
and its path from the root is independent. Hence $S=\sum_{i\ge0}1/w_i<\infty$.

Start from a fixed set of $zw_m$ vertices at level $m$. Let $U_i(t)$
count their reached descendants at level $i$, divided by $w_i$.
At fixed $t$ this is a martingale in $i$. The next count before division
has conditional law $\operatorname{Bin}(w_{i-1}U_{i-1}(t)d_i,p_i)$.
Adding the variances of the increments gives
\begin{equation}\label{eq:counts}
 \mathbb E U_i(t)=z,\qquad
 \operatorname{Var}U_i(t)=z\sum_{m<h\le i}(1-p_h)/w_h.
\end{equation}

\subsection{One decrease}
There is a constant $a\in(0,1/4)$ depending only on $C,\epsilon$ with
the following property. Fix $H\ge1$ and $z\le H$. Use the same starting
set at each of $M=\lfloor e^{k/40}\rfloor$ consecutive trial times
spaced $e^{-k/20}$ apart. Put $b=\lceil e^{2k}\rceil$.
The probability that no trial gives $U_b\le(z-a)_+$ is at most
\begin{equation}\label{eq:failure}
 \frac{2H}{a^2}\sum_{i>m}1/w_i+o_H(1)
\end{equation}
as the integer $k$ tends to infinity with $e^{k/4}>m$. The error is
uniform in the starting set, depth $m$ in this range and time origin.

For $N=\lceil e^k\rceil$, integration gives $\sum_{i=N}^b1/w_i\ge c/k$.
Thus \eqref{eq:static} gives $q_{i,b}\le C_1 k/w_i$ for $i<N$.
We need a short range where two paths rarely split and both continue.
Put $L=\lfloor e^{k/8}\rfloor$. Choose an integer $e^{k/4}\le n\le e^{k/2}$ with
\[
 \sum_{i=n}^{n+L}1/w_i\le e^{-k/4}.
\]
Such an $n$ exists for large $k$: the average is $O(S e^{-3k/8})$,
since each summand occurs at most $L+1$ times.

Reveal all histories through level $n$. Call a trial good if $U_n\le z+a$.
By \eqref{eq:counts} and Chebyshev's inequality the expected fraction
of bad trials is at most $H\sum_{i>m}1/w_i\,/a^2$. Markov's inequality
accounts for the first term of \eqref{eq:failure}. From now on condition
on the entire exposure, with at least $M/2$ good trials.

At each good time select $\lceil3aw_n\rceil$ reached vertices in a fixed
order, or all if fewer. The chance that none reaches $b$ is at least
\[
 (1-q_{n,b})^{\lceil3aw_n\rceil}\ge e^{-8C_1ak}
\]
for large $k$, since $w_n\ge e^{k/4}$ and $\log(1-x)\ge-2x$ for $0\le x\le1/2$.
If vertices remain, $z>2a$. Their independent contribution to $U_b$
has mean at most $z-2a$, hence is at most $z-a$ with probability at
least $a/(z-a)\ge a/H$. If none remain the contribution is zero.
Choose $8C_1a<1/200$. Each good trial succeeds with probability at least
$(a/H)e^{-k/200}$.

\subsection{Dependence between trials}
Consider two good times at distance $\tau$. Pair the two descendant
counts at depth $b$ for each starting vertex at level $n$, using zero
when that vertex is not reached. Different vertices give independent
pairs. For one common start, the expected number of common reached
vertices at level $i$ is
\[
 \frac{w_i}{w_n}\prod_{n<h\le i}\bigl(p_h+(1-p_h)e^{-\tau}\bigr)
 \le \frac{w_i}{w_n}e^{-c\tau(i-n)},
\]
by the refresh law and $\tau\le1$. If both counts are positive, two
successful paths agree through $n+L$ or split at some $n\le i<n+L$.
At a common vertex at depth $i$, a union bound over ordered distinct
children bounds the probability of such extensions by
\[
 (d_{i+1}p_{i+1}q_{i+1,b})^2\le(C_1k/w_i)^2.
\]
This uses independence between children, not between times.
Summing the joint positivity probabilities over the at most $(H+1)w_n$
common starts therefore gives at most
\[
 (H+1)\left(w_{n+L}e^{-c\tau L}+C_1^2k^2\sum_{i=n}^{n+L-1}1/w_i\right)
 =O_H(e^{-k/5}).
\]
Indeed $w_{n+L}\le e^k$ eventually and $\tau L\ge e^{3k/40}/2$.
The sum of products of marginal positivity probabilities is at most
$(H+1)C_1^2 k^2/w_n$, also $O_H(e^{-k/5})$.

For each pair subtract the product law from its law. On the strictly
positive quadrant the sum of absolute differences is bounded by the
two corresponding positivity terms added together. Each row and column
sums to zero, so the same bound holds on each punctured axis and at the
origin. Replacing the pair laws one at a time thus changes any event
probability by $O_H(e^{-k/5})$ in total. Under the replacement the two
trials are independent with unchanged marginals. This bounds the absolute
covariance of their success indicators.

For the number $V$ of successes among good trials we now have, still
under the conditional law,
\[
 \frac{\operatorname{Var} V}{(\mathbb E V)^2}
 \le C_{H,a} e^{k/100}(M^{-1}+e^{-k/5})=o_H(1).
\]
Chebyshev's inequality and integration over the exposure prove
\eqref{eq:failure}.

\subsection{From a decrease to extinction}
Fix a level $l$ and a bounded open interval $I$. Start all level-$l$
vertices at a fixed time inside $I$. Given $\eta>0$, choose $H\ge1$
so the probability of a normalized count above $H$ at any one prescribed
depth $m\ge l$ is below $\eta$. This uses the constant mean, not a
simultaneous bound. Set $r=\lceil H/a\rceil$. Choose $m$ so large that
the first term of \eqref{eq:failure} is below $\eta/r$ from depth $m$ onward.

Reveal through $m$. Discard the event that the normalized count exceeds
$H$. Each successful decrease preserves this upper bound.
The reached set stays constant on some right
neighborhood inside $I$. Place the trials immediately to the right,
starting one spacing later. Choose the first sufficiently large $k$
with $e^{k/4}>m$ for which the trials fit and the uniform error in
\eqref{eq:failure} is below $\eta/r$. This is possible since their span
including the first spacing tends to zero. Reveal through $b$ and use
the first success as the next time, with new depth $b$ and the reached
set there as the next starting set. Stop on extinction or failure.

All possible times belong to a fixed countable set, so none is a switch
almost surely. Each new depth is chosen from the preceding exposure.
Partitioning by the countably many depth histories shows that levels
beyond the current depth retain their original independent law. Thus
each step fails with conditional probability at most $2\eta/r$.
At most $r$ successes give extinction, so the probability of finding
extinction in $I$ is at least $1-3\eta$. Let $\eta$ decrease to zero.

For fixed $l$, failure to reach some finite depth is open in time by
the closed convention. Testing rational intervals gives density almost
surely. Intersect over $l$ and apply Baire's theorem. This intersection
is exactly the set of graph-wide failures, since every infinite cluster
contains a descending ray and the tree is locally finite.

\section{The quadratic case}

\noindent\textbf{Question 1} (Peres, Schramm and Steif, p.~513).
``In the spherically symmetric tree case, if $w_k\asymp k^2$, is it the case that with positive probability the set of times $t\in[0,1]$ at which the root percolates has infinitely many connected components?''

\begin{theorem}
No. If $w_i\asymp(i+1)^2$, then almost surely $\partial Z$ is locally finite.
\end{theorem}

We count short intervals that can contain a boundary point without a
refresh. The same test detects times with exactly one open ray from
the root. It gives local finiteness for these two types of times, but
does not count boundaries at refreshes. We show that any accumulation
of boundaries forces a unique ray. A measure argument then excludes
even a single such accumulation.

The numbers $d_i$ are bounded, since $d_i=w_i/(p_iw_{i-1})$.
Write $q_i$ for survival from level $i$ at a fixed time. Then
$q_i\asymp1/(i+1)$. Indeed \eqref{eq:static} gives the upper bound.
For the lower bound apply Cauchy--Schwarz to the normalized count
in \eqref{eq:counts} with $m=i$, $z=1/w_i$. The probability of reaching
level $b$ is at least $(1+w_i\sum_{h=i+1}^b1/w_h)^{-1}$. Let $b\to\infty$.

\subsection{Survival throughout a short interval}
For a vertex at depth $l\ge1$, the probability of survival throughout
an interval of length $c_0/l$ is at least $c_1/l$ for fixed positive
$c_0,c_1$ independent of $l$. The ray can change with time.

To see this, multiply the count of descendants reached at depth $i$
by $l/w_i$ and call the result $Y_i$. At fixed time, \eqref{eq:counts}
gives $\mathbb E Y_i\asymp1/l$ and $\mathbb E Y_i^2\le C/l$.
For $i\ge2l$, \eqref{eq:static} gives $\mathbb P(Y_i>0)\le C/l$.
Thus $\mathbb P(Y_i\ge\gamma)\ge c/l$ for some fixed $0<\gamma<1$.
Indeed the values below $\gamma$ contribute at most $C\gamma/l$ to
the mean. Apply Cauchy--Schwarz to the rest.

Put $a=2^jl$, $b=2a$, $s=2^{-j/4}$. For $\gamma/4\le r\le\gamma$ consider
\[
 B=\{Y_a>r-s/4,\ Y_b<r-3s/4\}.
\]
At fixed time, $\mathbb P(B)\le (C/l)\exp(-c'2^{j/2})$ for large $j$.
Indeed, condition on the reached set at $a$ and put $y=Y_a$.
Each vertex contributes independently to $Y_b$. By \eqref{eq:counts}
its second moment divided by its mean is at most
$l\sum_{i=a}^b1/w_i\le C2^{-j}$. Since $e^{-x}\le1-x+x^2/2$ for $x\ge0$,
the conditional Laplace transform at $t>0$ is at most
$\exp(-ty+Ct^2y2^{-j})$. Take $t=\delta s2^j$ for small fixed $\delta$.
For $y>r-s/4$ the exponent in the lower-tail bound is at most
$-ts/2+Ct^22^{-j}$, by monotonicity in $y$. Multiply by
$\mathbb P(Y_a>0)\le C/l$.

To control all times, let $DG$ sum the conditional mean absolute changes
of a finite observable $G$ under one refresh of each coordinate. Let
$\mathcal L G$ denote the corresponding signed sum. Then
\[
 \|DY_i\|_2\le3i\|Y_i\|_2.
\]
Indeed the downward part is at most $iY_i$ by counting edges of open
paths. Twice that part plus $\mathcal L Y_i$ equals $DY_i$.
Products of centered edge variables are orthogonal eigenfunctions of
$\mathcal L$ with eigenvalue minus their degree. The path polynomial
$Y_i$ has degree at most $i$, proving the bound.

Let $F$ be the product of two factors clipped to $[0,1]$:
$4(Y_a-r+s/4)/s$ and $4(r-3s/4-Y_b)/s$. It vanishes off $B$ and
equals one when $Y_a\ge r$, $Y_b\le r-s$. On an interval of length
$1/l$ its expected total variation is at most
\[
 \frac{8}{ls}\mathbb P(B)^{1/2}(\|DY_a\|_2+\|DY_b\|_2).
\]
Indeed the expected jump sum is $\mathbb E DF/l$ by stationarity and
the clock rates. A nonzero change has at least one endpoint in $B$.
Exchange endpoints by reversibility, use the slopes $4/s$, and apply
Cauchy--Schwarz. At a switch the closed convention chooses one adjacent
state, so it adds no variation. Adding the initial probability of $B$
bounds the probability of ever reaching $F=1$ by $Ce^{-2j}/l$ for large $j$.

Choose $J$ so that $\sum_{j\ge J}2^{-j/4}<\gamma/4$ and the summed
error is below $c/(4l)$. Start with $r_J=\gamma/2$ and put
$r_{j+1}=r_j-2^{-j/4}$. For $a=2^Jl$ the expected variation of $Y_a$
over $h=c_0/l$ is at most $2ha\mathbb E Y_a$, since expected upward
and downward changes agree. Choose $0<c_0\le1$ so the probability of
variation at least $\gamma/2$ is below $c/(4l)$. With probability at
least $c/(2l)$ the count starts at or above $\gamma$, varies by less
than $\gamma/2$ at this depth, and no subsequent bound fails.
At every time the counts then stay positive at all dyadic depths.
Finite branching gives survival, as claimed.

\subsection{An interval test}
Fix an interval of length $h=c_0/l$. From level $i\le l$ let $u_i$
be the probability of reaching level $l$ by initially open unrefreshed
edges, ending at a vertex that survives throughout the interval. Thus
$c_1/l\le u_l\le q_l$ and $u_{i-1}=1-(1-p_ie^{-h}u_i)^{d_i}$.
The recursion for $q_i$ omits $e^{-h}$. The weighted average in the
proof of \eqref{eq:static} increases with $x$, since larger $x$ shifts
weight toward smaller indices. Hence $\Delta_i=1/u_i-1/q_i$ satisfies
\[
 d_ip_i\Delta_{i-1}\le e^h\Delta_i+(e^h-1)/q_i.
\]
Divide by $w_i$ and iterate. Since $lh=c_0$ and $\Delta_l=O(l)$,
\[
 q_i-u_i\le q_i^2\Delta_i\le Cw_iq_i^2
 \left(\frac l{w_l}+h\sum_{j=i+1}^l\frac1{w_jq_j}\right)
 \le C'\left(l^{-1}+h\log(l/i)\right),\quad 1\le i\le l.
\]
These deficits have bounded sum by integration.

Suppose the interior contains a unique-ray time or a boundary time
without a refresh. Follow a ray to level $l$, using closedness of $Z$
in the boundary case. Every path edge is open somewhere on the interval.
The endpoint reaches $2l$ using edges open at some time in the interval,
not necessarily simultaneously. At each step $i$, no sibling edge can
stay initially open without refresh and lead to a successful $u_i$ event.
Otherwise there are two rays, or in the boundary case the common finite
prefix remains open nearby and gives survival on a neighborhood.

For a prescribed path these tests use disjoint edge sets. Each edge
is open somewhere with probability at most $p_i(1+h)$ by counting
the initial state and the refreshes that give an open state.
From $l$ to $2l$ these probabilities stay bounded away from one for
large $l$, and the relative expected counts are at most
$(w_i/w_l)(1+h)^l=O(1)$. Thus \eqref{eq:static} bounds continuation by
$C/l$. Summing over paths gives the following bound for passing the test:
\[
 \frac{Cw_l}{l}\prod_{i=1}^l(1-p_ie^{-h}u_i)^{d_i-1}
 \le\frac{C'w_l}{l}\prod_{i=1}^l(1-p_iq_i)^{d_i-1}\le\frac{C''}{l}.
\]
The first comparison follows by taking logarithms, using bounded degrees,
$p_i\le1-\epsilon$ and the summed deficits. For the second, the arithmetic
mean of $1,(1-p_iq_i),\ldots,(1-p_iq_i)^{d_i-1}$ exceeds or equals
the geometric mean. Thus each factor is at most
$(q_{i-1}/(d_ip_iq_i))^2$. Telescope and use $w_lq_l^2\asymp1$.

Cover a unit interval by $O(l)$ such intervals with overlapping interiors.
Fatou's lemma gives an almost surely finite lower limit for the number
passing the test. Each finite list of distinct times of the indicated
types needs that many passing intervals for all large $l$. Hence their
union is locally finite. The single-interval bound also excludes either
type at any deterministic time almost surely. The same proof applies
to each descendant tree, with constants depending on its root.

\subsection{Accumulation forces a unique ray}
The clock of an edge at level $i$ is independent of the subtrees rooted
at that level. Thus the conclusion for a fixed time applies at each ring:
survival in each such subtree is almost surely locally constant there.
This holds at all refreshes by countability.
The other edges through level $i$ are locally constant as well. Hence a
boundary at a refresh is isolated.

At a boundary without a refresh, every vertex along a surviving ray
has a subtree boundary there, since its prefix stays open nearby.
Two rays imply simultaneous boundaries in disjoint child subtrees.
For each such pair use a common grid with the smaller of the two short
interval constants. The tests cost $O(l^{-2})$ per interval by independence.
Sum over $O(l)$ intervals and let $l$ increase, then take the countable
union over pairs and unit intervals. Thus every boundary accumulation
point has exactly one ray.

\subsection{A measure on the possible accumulation times}
Suppose with positive probability there are infinitely many boundary
points in $[0,1]$, which suffices by stationarity. Select their leftmost
accumulation point $T$. This is measurable. An open interval meets the
boundary exactly when it meets both $Z$ and its complement. For $Z$ test
rational compact subintervals by nested finite-level connection sets.
These sets are compact on the test interval, so nonemptiness at each
depth suffices. For the complement test rational times.
Infinitude in an open interval
is equivalent to finding arbitrarily many disjoint rational open
subintervals meeting the boundary. Thus take the infimum of rational
$r>0$ giving infinitely many points in $(0,\min(r,1))$.

Use the right-continuous process $X_t$ now. It agrees with the closed
convention at $T$, which is not a refresh. Unique-ray states form a
Borel set: require survival and exclude splits into two surviving child
branches at any reached vertex. By inner regularity restrict to an event
$E$ of positive probability where $X_T$ belongs to a compact subset $K$
of these states. Enumerate the edges. Let $f_n$ be the density of the
first $n$ coordinates of $X_T$ given $E$, relative to stationarity $\pi$.
For the refresh semigroup $P_v$ put
\[
 R=\int_0^\infty e^{-v}P_v\,dv,\qquad I_n=\langle f_n,Rf_n\rangle_\pi.
\]
The random variable $W_n=\int_0^\infty e^{-v}f_n(X_v)\,dv$ has second
moment $I_n$: integrate over the two triangles using stationarity and
$2\int_0^\infty e^{-2t}\,dt=1$. Its conditional mean given the past
through $t$ dominates $e^{-t}Rf_n(X_t)$ by the Markov property.
Doob's inequality on rational times and right continuity give
$\|\sup_{0\le t\le1}Rf_n(X_t)\|_2\le2e\sqrt{I_n}$.
Since $Rf_n$ uses only the first $n$ edges,
\[
 \mathbb P(E)I_n=\mathbb E[\mathbf1_E Rf_n(X_T)]\le2e\sqrt{I_n}.
\]
No stopping-time assertion about $T$ is needed.

The measures $f_n(X_t)\,dt$ on $[0,1]$ form a martingale against each
continuous test function as we expose independent edge histories. This
follows from consistency of the finite marginals. Their masses have
second moments at most $e^2 I_n$, uniformly bounded. Almost sure
convergence on a countable dense family including one, and compactness
for bounded masses, give a weak limit $\mu$. Uniform integrability gives
$\mathbb E\mu([0,1])=1$.

Expand $f_n$ in orthonormal products of centered standardized coordinates.
The coefficient $c_B$ for a finite edge set $B$ stabilizes once included,
and $P_v$ acts by $e^{-v|B|}$. Thus
$\sum_B c_B^2/(1+|B|)=\sup_n I_n<\infty$.
The mass of an open strip under the limiting product measure is at most
the lower limit of its masses before passage to the limit. Thus by Fatou,
\[
 \mathbb E(\mu\otimes\mu)\{|t-u|<\delta\}
 \le 2\sum_B c_B^2\int_0^\delta e^{-v|B|}\,dv.
\]
Indeed the finite expansions give this bound by stationarity before
taking limits. For $0<\delta\le1$ each integral is at most $2/(1+|B|)$.
Dominated convergence excludes atoms almost surely.

If neither adjacent state at a time belongs to $K$, finitely many
coordinates exclude both by compactness. Near that time those coordinates
take only the two adjacent patterns. Hence the densities vanish throughout
a relative open interval with rational endpoints around that time for
all sufficiently large $n$. Weak convergence gives this interval zero
mass. These intervals form a countable family. The support therefore
lies in the union of the countable
refresh times and the finitely many unique-ray times found above.
This contradicts atomlessness and mean mass one. Thus the boundary is
locally finite, and cutting $[0,1]$ at its boundary points gives only
finitely many components of $Z\cap[0,1]$.

\section{Summable influence and a null set of visits}

\noindent\textbf{Question 2} (Peres, Schramm and Steif, p.~513).
``Under the assumption of Theorem 1.4, is it the case that
$\{t\in[0,1]\colon\ \rho\overset{t}{\leftrightarrow}\infty\}$ has finitely many connected components a.s.?''

Here the graph is connected, percolates at a fixed time and can have
edge-dependent probabilities. The hypothesis is $\sum_e I_\rho(e)<\infty$,
where $I_\rho(e)$ is the static probability that $e$ is pivotal for root
survival. Spherical symmetry is not required.

The literal answer is no. The extra point of the following example
is that even edges of strictly positive influence can hide exceptional visits.

\begin{theorem}
There is a tree of maximum degree six
with all probabilities $1/2$, positive root survival probability and
strictly positive summable root influences. With positive probability
the survival set in $[0,1]$ contains an interval of positive length
and has uncountably many singleton components.
\end{theorem}

This is a null-set counterexample. Theorem 1.4 of Peres, Schramm and
Steif gives equality almost everywhere with a function $g$ of bounded
variation. On a locally finite graph this already implies that only
finitely many components have positive length. Indeed the survival set
$F$ in $[0,1]$ is closed by finite-distance tests. Choose interior points
in $r$ different nondegenerate components and one point in each intervening
open gap, avoiding the null set of disagreement. Alternation gives
$2(r-1)\le\operatorname{Var}(g)$. At every continuity point of $g$ in
$F$ outside the null set, $g>1/2$ nearby. No open gap can lie there.
Thus such points are interior to $F$. Since $g$ has only countably many
discontinuities, the singleton components together have measure zero.
In particular the answer becomes yes if every visit has positive
occupation in every neighborhood: outside the finite union of nondegenerate
components each point has a neighborhood of zero occupation.

\subsection{The exceptional visits}
Start with a tree $B$ where each vertex has two children, except that
the steps to levels $4^j$, $j\ge0$, have four children per parent.
Then $w_n=2^{1+\lfloor\log_4 n\rfloor}\asymp\sqrt n$ for $n\ge1$.
By \eqref{eq:static}, static survival has probability zero. Thus survival
times have zero Lebesgue measure almost surely by Fubini.

On $J=[2/3,1]$, let $X_n(t)$ count reached level-$n$ vertices divided
by $w_n$. For two independent uniform paths to level $n$, the probability
of sharing the first $k$ edges is $1/(2^kw_k)$. At times separated by
$0<u\le1$, each shared edge multiplies the normalized pair probability by
$1+e^{-u}\le2e^{-cu}$ for an absolute $c>0$. Grouping by exact common
length and bounding its probability by the corresponding tail gives
\[
 \mathbb E[X_n(t)X_n(t+u)]\le1+\sum_{k=1}^n e^{-cku}/w_k\le C u^{-1/2}
\]
by integral comparison. Against each continuous test function the measures
$X_n(t)\,dt$ form a martingale in the exposed levels, bounded in $L^2$
by this estimate. Convergence on a countable dense family including one
gives almost sure weak convergence by compactness for bounded masses.
The limit has expected mass $|J|$ by uniform integrability. Its expected
product mass on the open strip $|t-s|<\delta$ is at most $C'\sqrt\delta$
by weak convergence and Fatou's lemma. Hence it has no atoms.
The measure lives on every closed level-connection set by nesting,
and thus on survival times by finite branching. Positive mass therefore
gives uncountably many visits with positive probability.

\subsection{Giving every edge positive influence}
At each level-$n$ vertex of $B$, including the root, attach a path of
length $L_n=3n+b$ leading to a fresh ternary tree. Call the path a
connector. We choose the integer $b\ge1$ below. In the ternary tree
the survival probability $q$ is the positive fixed point of
$f(x)=1-(1-x/2)^3$. Iteration from one decreases to it since $f'(0)>1$
and $f$ is strictly concave. Its total influence $D$ is finite: at step
$k$ the sum is at most $3^k2^{1-k}(1-q/2)^{2k}$, since the preceding
path must be open and both sibling branches must fail at each split.
The geometric ratio is $f'(q)<1$.

The modified root survives through its own connector with positive
probability. For any tested edge prescribe a finite open path from the
root through it to a ternary descendant, leaving the tested edge free.
Close all side branches along the path before that descendant and
require survival below it. This event has positive probability and
makes the edge pivotal.

Even forcing one edge open in $B$ leaves its static survival probability
zero, by conditioning. Hence pivotality of an original edge requires a
fully open connector below it when the edge is forced open. Each connector
has only $n$ original ancestors. Its own edges require the other $L_n-1$
edges open. Pivotality in its ternary tree requires local pivotality and
an open connector. Ignoring access from above gives
\[
 \sum_e I_\rho(e)\le\sum_{n\ge0}2^nw_n\,2^{-L_n}(n+2L_n+D)<\infty.
\]

On $J$ each connector takes only its initial configuration and the
right limits after refreshes. Switches do not coincide, so the closed
convention adds no configuration. Given the clocks, each listed
configuration is fully open with probability $2^{-L_n}$. Thus the
expected number of connectors ever fully open there is at most
$\sum_n2^nw_n(1+L_n)2^{-L_n}<1$ for large $b$.
With positive probability no nonroot connector opens fully on $J$.
Independently, keep the root connector open throughout $[0,1/3]$ and
close one edge in the intervening gap through time one. In its ternary
tree the initially open edges without refresh through $1/3$ have
probability $e^{-1/3}/2>1/3$, so the same fixed-point argument gives
positive probability of survival throughout that interval.

These requirements are independent of $B$. On $J$ the modified root
then survives exactly at the original visits. Uncountably many of them
lie in the interior of $J$ with positive probability. Each is a singleton
component even in $[0,1]$, since the visits in $J$ have measure zero.

\section{A gap ending without a flip}

\noindent\textbf{Question 4} (Peres, Schramm and Steif, p.~513).
``Are the boundary points of the connected components of $\mathbb R\setminus Z$ always flip times?''

\begin{theorem}
No. On a binary tree with level probabilities in $[1/2,3/4]$ and positive
static survival, a complementary interval can end at a nonflip time
with positive probability.
\end{theorem}

We compare two ways to enter $Z$. An edge can open when its subtree
already survives. Alternatively it can open slightly earlier and wait
for a visit in the subtree. To count the second possibility without
duplication, we protect a segment of the visiting ray against refreshes.

Number levels starting at a large integer $m$ for the root. Put
$L_i=\log i(\log\log i)^2$, $W_i=iL_i$ and $p_i=W_i/(2W_{i-1})$ for
$i>m$. These probabilities lie in the stated range since $W_i$ increases
and successive ratios tend to one. Write $H_j(v)$ for the probability
of survival somewhere on $[0,v]$ from a vertex at depth $j$. As in the
quadratic case, \eqref{eq:static} and \eqref{eq:counts} give
\[
 q_j=H_j(0)\asymp\left(W_j\sum_{i\ge j}1/W_i\right)^{-1}
 \asymp(\log\log j)/W_j
\]
by integration. All constants below are uniform in $m$. Put $P=H_m(1)$.

A compact interval contains a visit exactly when it contains a connection
to each finite depth, possibly at different times. This follows from
nesting, closedness and finite branching. These tests are measurable
even for variable endpoints, by the finite lists of switches at each
depth. They locate the first visit by testing initial subintervals.
At that time one can test a prescribed finite prefix for connection
and absence of refreshes, and its endpoint for survival by all finite
depths.

\subsection{Counting possible openings}
For an edge $e$ to depth $j$, let $B_e(t)$ require connection to its
parent at $t$ and no root ray avoiding $e$ anywhere on $[0,t]$. This
event uses neither $e$ nor its descendants. Put
\[
 b_j=\sum_{e\text{ to depth }j}\int_0^1\mathbb P(B_e(t))\,dt.
\]
The probability of a first visit in $(0,1]$ by a flip at depth $j$
is at most $b_jq_j$. Indeed the switching edge must be pivotal, so
$B_e(t)$ and subtree survival both hold. The independent clock has
intensity one. Counting all its refreshes covers both switch directions.

Fix large $N$ and put $v=1/(N\log^4 N)$. For $\sqrt N\le j\le N$,
$j>m$, let $G_j$ be the probability of a subtree visit on $[0,v]$
with the following property. At the first visit some surviving ray
has no refresh along its prefix to depth $N$ during $[-v,v]$. We claim
\begin{equation}\label{eq:openings}
 \sum_{j>m,\ \sqrt N\le j\le N} b_j G_j\le C P.
\end{equation}

Require $e$ closed at $-1$ with a single refresh on $[-1,1]$, opening
at $r$. The density in $r$ is $(1-p_j)p_je^{-2}$. Require the event
defining $G_j$ shifted to start at $r$. Let $u$ be the first delay,
and require $t=r+u\in[0,1]$ and $B_e(t)$. By stationarity the delay
on this subtree event has a fixed subprobability law of mass $G_j$,
independent of $r$. For each $0\le u\le v$, integration over $r$ covers
every $t\in[0,1]$, even for an atom at $u=0$. Thus the probability for
this edge is at least $cG_j\int_0^1\mathbb P(B_e(t))\,dt$.

The first root visit is then at $t$. Before $r$ the edge is closed,
and from $r$ until $t$ its subtree fails. All rays at $t$ use $e$.
Two qualifying edges must therefore lie on the same ray at the same
first time. Use the ray witnessing the shallower edge. The deeper
opening lies in $[t-v,t]\subset[r-v,r+v]$, contrary to the protected
prefix. This disjointness proves \eqref{eq:openings}.

\subsection{Estimating the cost of protection}
For $0<v\le1$ we have
\[
 H_j(v)\ge c\left(W_j\sum_{i\ge j}\frac1{W_i(1+(i-j)v)}\right)^{-1}.
\]
Indeed average the normalized descendant count at finite depth over
$[0,v]$. For two uniform paths sharing exactly $i-j$ initial edges,
the normalized pair probability at separation $u$ is
$\prod_{h=j+1}^i\frac{p_h+(1-p_h)e^{-u}}{p_h}$.
Multiply by the bound $2^{j-i}$ on the chance of that common length.
This gives at most $(W_j/W_i)e^{-c(i-j)u}$. Averaging over two uniform
times bounds the exponential factor by $C/(1+(i-j)v)$. Apply
Cauchy--Schwarz to the average count of mean one and use nesting.
For $j=m$, $v=1$ the denominator is $O(\log m)$ by the harmonic sum
through $2m$ and the bound $Cm/i^2$ thereafter. Hence $q_m/P=o(1)$.

Return to $v=1/(N\log^4 N)$. Through $1/v$ use $L_i\ge cL_N$ for
$i\ge j\ge\sqrt N$. The remaining sum without the factor $W_j$ is at
most $C\sum_{i>1/v}1/(vi^2 L_N)$. Consequently
\[
 H_j(v)\ge\frac{c L_N}{W_j(\log(2N/j)+\log\log N)}.
\]
If protection fails at the first visit, a prefix to $N$ is open
somewhere on $[0,v]$ and has a refresh on $[-v,v]$. The expected
number of such prefixes is at most $CNvW_N/W_j$. Indeed each edge
opens somewhere with probability at most $p_i(1+v)$, and conditional
on this its refresh probability on the doubled interval is at most
$2v/p_i\le4v$. Also $(1+v)^N$ is bounded. Independently, continuation
from the endpoint to $2N$ using edges ever open on $[0,v]$ costs
$O(1/N)$ by \eqref{eq:static}, since relative expected counts are
bounded and probabilities stay away from one. The resulting loss
$O(NvL_N/W_j)$ divided by the displayed lower bound is at most
$CNv\log N=C/\log^3 N$, uniformly in $j$. Thus the bound holds for
$G_j$ with a smaller constant.

\subsection{Summing over depths}
Put $a_j=b_jq_j/P$. Substitution in \eqref{eq:openings} gives
\[
 \sum_{j>m,\ \sqrt N\le j\le N}a_j
 \frac{\log N\log\log N}{\log(2N/j)+\log\log N}\le C.
\]
Sum with weight $1/N$ for $M\le N\le M^4$, $M\ge m$. For $M<j\le M^2$
retain $j\le N\le j^2$. With $A=\log\log(j^2)$ the integral
\[
 \int_j^{j^2}\frac{dx}{x(\log(2x/j)+A)}
 =\log\frac{\log(2j)+A}{\log 2+A}\asymp\log\log j
\]
lower bounds the corresponding denominator sum. Hence each retained
coefficient is at least $c\log M(\log\log M)^2$, while the right side
costs $O(\log M)$. Sum the block bounds for $M=m^{2^k}$, $k\ge0$.
Since $\log\log M=\log\log m+k\log2$, this gives
$\sum_{j>m}a_j=O(1/\log\log m)$. Conditional on a visit, the chance
of starting in $Z$ or first visiting by a flip is at most
$q_m/P+\sum_{j>m}a_j=o(1)$. For large $m$ a positive first visit without
a flip thus has positive probability. It ends the gap containing zero.

\section{An interval of survival with no adjacent gap}

\noindent\textbf{Question 5} (Peres, Schramm and Steif, p.~513).
``If $Z$ has connected components of positive length, do the boundary
points of these intervals have to also be boundary points of intervals
in $\mathbb R\setminus Z$?''

\begin{theorem}
No. On a locally finite spherically symmetric tree of unbounded degree with all edge
probabilities $1/2$ and positive fixed-time survival, the following
occurs with positive probability. A component of $Z$ contains $[0,1/4]$
and has a finite right endpoint approached from above by points of $Z$.
\end{theorem}

We move the first gap to the left at each new depth. Each time we
save one visit between the new gap and the old one. The saved visits
must survive all subsequent extensions.

At each terminal depth count the vertices reached from the root.
Put $K=200$. Require at least $K$ throughout $[0,1/4]$ and at each
previously saved time. Require a first open interval of zero count in
$[0,1]$ with left endpoint $T<1$, preceded by an interval of count one.
Initially give the root $K$ children. Condition on all edges starting
open and each switching exactly once in $[0,1]$, in $(1/4,3/4)$.
This event has positive probability and gives the requirements.

Choose positive error allowances for successive extensions with sum
less than $1/2$. For the current allowance $\eta$, condition on all
previous successes. Choose deterministic $J$ large and $a>0$ small so
that, except with probability below $\eta/4$, there are at most $J$
old refreshes and one fixed reached vertex alone on $(T-a,T)$, with
$T-a>1/4$. Such choices exist by finiteness and absence of simultaneous
refreshes. Fix any such history. The following estimates are uniform
in that history.

For a large integer $M$, set $L=\lceil e^{6M}\rceil$ and $D=M2^L$.
From every terminal vertex grow $D$ paths of length $L$, disjoint
except at their start. At a fixed time with $n$ old vertices reached,
the new count has law $\operatorname{Bin}(nD,p)$, with $p=2^{-L}$
and mean $nM$. We check three requirements.

\paragraph{Preserve the visits.}
On an interval of constant old configuration with $n\ge K$, the
probability of ever dropping below $K$ is at most
\[
 (1+nML)e^{-nM/8}.
\]
Indeed, for $X$ binomial with $nD$ or $nD-1$ trials,
$\mathbb P(X<K)\le e^K\mathbb E e^{-X}
\le\exp(K-(1-e^{-1})(nM-p))\le e^{-nM/8}$ for large $M$.
Use this first at the start. A later loss requires a refresh on a
previously open path with fewer than $K$ other paths open. The expected
number of such refreshes is at most $nDpL e^{-nM/8}$ by independence
and the unit clock rates. At switches the closed convention chooses
one adjacent state. Summing over at most $J+1$ intervals meeting
$[0,1/4]$ costs $o(1)$ since $K/8>6$. At finitely many saved times
the fixed-time estimate suffices.

\paragraph{Exclude losses of the last paths at old switches.}
On $[0,T)$ the old count has positive right limits. At each old switch
there the new right limit therefore vanishes with probability at most
$(1-p)^D\le e^{-M}$. The total cost is at most $Je^{-M}$.

\paragraph{Create a gap and save a later visit.}
Use $r=\lfloor e^{3M}\rfloor$ trial times in the first half of
$(T-a,T)$ with spacing at least $a/(4r)$. Each has probability
$\pi=(1-p)^D\ge e^{-2M}$ of zero count. At separation $u$ one path
is open twice with probability
$p((1+e^{-u})/2)^L\le p e^{-cLu}$ for an absolute $c>0$.
By independence across paths the joint probability of two zero counts
divided by $\pi^2$ is at most
\[
 \left(1+\frac{p e^{-cLu}}{(1-p)^2}\right)^D
 \le\exp(CM e^{-cLa/(4r)})=1+o(1).
\]
The variance of the number of empty trials divided by its squared mean
is at most $1/(r\pi)+o(1)=o(1)$. Thus with probability tending to one
some trial is empty. At the later time $T-a/4$ the count is at least
$K$ with probability tending to one by the binomial estimate with $n=1$.
Save this time.

Choose $M$ deterministically so the three errors together cost less
than $3\eta/4$. The new first gap starts before the saved time, which
precedes $T$. It starts at a new switch, so only one path disappears
and the preceding count is one. This completes the induction. All
branching numbers are deterministic and finite, though unbounded.
In particular, we choose $M$ using the conditional distribution of the
old histories, not the realized history. The saved times depend only
on levels already exposed when we save them.

With positive probability every stage succeeds. The gap starts decrease
strictly to $T_*\ge1/4$. Every time in $[0,T_*]$ and every saved time
reaches every terminal depth, by nesting. Finite branching gives survival
there, in particular positive static survival probability at zero.
Times inside the finite-depth gaps fail permanently at all greater
depths. Choose one in each gap arbitrarily close to its start, with
the distances tending to zero. These failures approach $T_*$ from above,
so the component containing zero ends at $T_*$. The saved visits also
approach $T_*$ from above, excluding any adjacent complementary interval.

\section{The closure of the flip times}

\noindent\textbf{Question 6} (Peres, Schramm and Steif, p.~513).
``If there are exceptional times of nonpercolation, is $Z$ the closure of the flip times?''

\begin{theorem}
Yes. On a spherically symmetric tree with positive fixed-time survival,
the closure of the root flip times is almost surely $\partial Z$.
If exceptional times of nonpercolation occur with positive probability,
then almost surely $\partial Z=Z$.
\end{theorem}

The second assertion is already in Peres, Schramm and Steif, Remark~(2)
after Theorem~1.3 (see also their Lemma~3.2). They note that the survival
set is totally disconnected in this case. Since $Z$ is closed, it equals
its boundary. We include the argument below. Our contribution is the
identification of that boundary with the closure of the flip times.

We first rule out the obstruction in Question 2. Every neighborhood of
every visit contains a positive amount of survival time. This lets us
find many distinct vertices that the root reaches as it passes from
failure to survival. We need only one of them to continue to infinity
at the instant of entry.

\subsection{Occupation near a visit}
Fix a compact interval $I$ of positive length with rational endpoints.
To detect a flip in $I$, list the switches of each edge in time order
within $I$. At each listed time, test connection to every finite depth
with that edge forced open and again with it forced closed. These
countably many tests make the event measurable.
Expose all edge histories through level $n$, generating $\mathcal F_n$.
For each vertex there, its set $D$ of connection times to the root in
$I$ is a finite union of nondegenerate closed intervals, possibly empty.
Indeed no switches coincide or occur at the endpoints, almost surely.
For the independent subtree below the vertex, write $S$ for its survival
times and $|\cdot|$ for Lebesgue measure. We show that
\[
 \mathbb P(S\cap D\ne\varnothing)\le 256\,\mathbb P(|S\cap D|>0).
\]
Here $D$ is fixed and nonempty. The constant must not depend on its
number of intervals or on $n$.

Stop at level $b>n$. For a leaf $x$ there, divide its connection
indicator from the given vertex at time $t$ by its mean to obtain
$A(x,t)$. Write $X_b(t)$ for its average over the leaves. By symmetry,
\[
 K_b(t,u)=\mathbb E[X_b(t)X_b(u)]=\mathbb E[A(x,t)X_b(u)].
\]
The normalized counts are martingales in depth. Their variance
increments at level $i>n$ are $(1-p_i)w_n/w_i$, by conditional binomial
variance. Their sum is finite by \eqref{eq:static}. Write $R_b$ for
the sum over $i>b$. We use the two-time calculation of H\"aggstr\"om,
Peres and Steif and the four orders of Khoshnevisan
\cite[Section~3]{Khoshnevisan}. We give the argument for level-dependent
probabilities and compare visits with occupation directly.

Take a nonempty finite list of times in $D$. On success, meaning some
leaf connects at a listed time, select one such pair by a fixed rule.
Let $p$ be the success probability and $\mu$ the conditional law of the
selected time on success. Put $Y=\int X_b\,d\mu$ and $J=\mathbb E Y^2$.
We claim $pJ\le256$.

Order leaves lexicographically and times chronologically. At $(x,t)$
reveal the states on paths to leaves up to $x$ at listed times up to
$t$, including both indices. On connection at $(x,t)$ the conditional
mean of $Y$ dominates the part of $\mathbb E[A(x,t)Y]$ from leaves
$y\ge x$ and times $u\ge t$. Indeed the revealed part of the path to
$y$ is exactly its common segment with the path to $x$, since descendants
of each vertex form a consecutive block. Each shared edge is open at
$t$, hence open at $u$ with conditional probability
$p_i+(1-p_i)e^{-|u-t|}$. The remaining edges are fresh. These factors
give exactly the mean conditional on the connection at $(x,t)$ alone.
The same argument works with either or both orders reversed, by
reversibility of each edge process.

For each order the maximum of these conditional means has $L^2$ norm
at most $4\sqrt J$. In fact the rectangular conditioning equals the
composition of two conditionings: the indicated paths at all listed
times, and all edges at the indicated times. Check this on products of
single-edge functions by independence, then use linearity on the finite
state space. Take the maximum of the inner conditional means before
applying the outer conditioning. Two applications of Doob's $L^2$
inequality give the bound. At the selected pair the four maxima together
dominate $\int K_b(t,u)\,d\mu(u)$. Integration on success and
Cauchy--Schwarz give $pJ\le16\sqrt{pJ}$.

Spread each atom at $t$ of $\mu$ uniformly over
$D\cap[t-\delta,t+\delta]$. Even at an endpoint this set has positive
length. For the resulting law $\nu$, continuity of $K_b$ gives
$\mathbb E(\int X_b\,d\nu)^2\to J$ as $\delta\downarrow0$.
For fixed $\nu$, the counts $X_m$ converge in $L^2(\mathbb P\times\nu)$
to a limit $X$ by the variance sum. This limit vanishes off survival
almost everywhere, since failure occurs at finite depth. Thus
$W=\int X\,d\nu$ has mean one and vanishes if $|S\cap D|=0$, almost surely.
Its conditional mean through depth $b$ is $\int X_b\,d\nu$.
Jensen's inequality bounds the mean square residual by
$\mathbb E\int(X-X_b)^2\,d\nu=R_b$. Hence Cauchy--Schwarz and then
$\delta\downarrow0$ give
\[
 \mathbb P(|S\cap D|>0)\ge (J+R_b)^{-1}\ge p/(256+R_b).
\]
Increase the lists to a dense subset of $D$. Each finite-depth hit
persists on a relative interval almost surely, since no subtree edge
switches at an endpoint of $D$. Thus the limiting $p$ dominates the
survival hit probability for every $b$. Now let $b\to\infty$.

Conditionally on $\mathcal F_n$, different vertices give independent
trials. For probabilities $a_v$ their union probability lies between
$(1-e^{-1})\min(1,\sum a_v)$ and $\min(1,\sum a_v)$, by the product
formula. Thus the conditional probability that $Z$ meets $I$ is at most
$256/(1-e^{-1})$ times that of positive occupation. As $n$ increases,
both converge almost surely to the corresponding indicators. This proves
the asserted occupation property simultaneously for all such intervals.

\subsection{Distinct entries}
Suppose the interior of $I$ contains both a visit and a failure.
Let $C_n(t)$ count reached level-$n$ vertices and let $q_n$ be their
individual static survival probability below that level. At the failure
$C_n=0$ for all large $n$. We use the conditioning argument from the
proof of Theorem~7.1 of Peres, Schramm and Steif. By conditional probability convergence and
Fubini, almost surely for almost every $t$,
\[
 1-(1-q_n)^{C_n(t)}\longrightarrow \mathbf1_Z(t).
\]
Positive occupation supplies a visit where this holds. Thus for all large
$n$ the count somewhere exceeds $1/q_n$ if $q_n\le1/4$, since
$(1-q)^{1/q}\ge e^{-4/3}$ in that range. Otherwise one reached vertex
suffices.

Whenever the exposed history has these two sizes, follow its successive
constant states from zero to the required size, in either time direction.
Choose the first admissible pair in a fixed enumeration. List distinct
vertices in order of first entry, breaking ties by a fixed order. At
each entry a single edge opens in the chosen direction. The closed
convention gives the larger set at the switch. Forcing that edge closed
leaves only vertices already listed before this switch.

For $q=q_n\le1/4$ use the first $r=\lfloor1/(2q)\rfloor$ entries.
Require the entering vertex to survive and all earlier listed vertices
to fail \emph{at this entry time}. This certifies a flip even for tied
entries. Given $\mathcal F_n$ each event has probability at least
$q(1-q)^{r-1}$. Each pair has probability at most $q^2$: keep only the
two successes, which use distinct subtrees. The number of qualifying
entries has mean at least $1/8$, since $rq\ge1/4$ and $(1-q)^{r-1}\ge1/2$.
Its second moment is at most $rq+r^2q^2\le1$. Cauchy--Schwarz gives
conditional flip probability at least $1/64$. For $q>1/4$ the first
entry alone suffices. The conditional probability of a flip in $I$
converges to its indicator. Thus almost surely every such mixed interval
contains a flip.

Conversely, forcing a pivotal switching edge closed gives failure at
finite depth. That failure persists on the side where the edge is closed,
since the other finitely many edges do not switch there near the given
time. Hence each flip belongs to $\partial Z$. Taking all rational
intervals proves the closure assertion.

Finally suppose graph-wide failure occurs somewhere with positive
probability. For any fixed open rational interval, stationarity and a
countable cover by translates give positive probability of such failure
there. For each $n$ consider the event that somewhere in this interval
no level-$n$ vertex has an infinite descending path. This is measurable
by openness of simultaneous failure and testing rational times. These
events decrease with $n$ and their probabilities have a common positive
lower bound. Their intersection is a tail event of independent edge
histories, hence almost sure. We need no common witness time: already
the event for $n=0$ gives a root failure in the interval. Thus $Z$ has
empty interior almost surely, as required.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
development and checking of the proofs, the literature search and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.

\end{document}